\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{183D49}
\definecolor{link}{HTML}{075C53}
\definecolor{muted}{HTML}{4C6271}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Explicit gaps between cube-full and powerful integers},
  pdfauthor={},pdfsubject={Number theory},pdfkeywords={cube-full integers, powerful numbers, square-full numbers, gaps between perfect powers, Erd\H{o}s Problem \#366, Hall's conjecture, Pillai's equation, spectral height inequality, Mordell equation}}
\makeatletter
\def\ps@gaps{%
 \def\@oddhead{\vbox{\color{muted}\small
 \hbox to\textwidth{\textsc{Cube-full and powerful integers}\hfil Explicit gaps}%
 \vskip 4pt\hrule height .25pt}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot
 \def\sectionmark##1{\markright{\thesection\quad ##1}}%
 \def\subsectionmark##1{}}
\makeatother
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}

\newcommand{\cL}{\mathcal L}

\newcommand{\cV}{\mathcal V}

\newcommand{\cI}{\mathcal I}
\newcommand{\eps}{\varepsilon}

\newcommand{\wt}{\widetilde}

\newcommand{\dR}{\,dR}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Gal}{Gal}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Explicit gaps between cube-full and powerful integers\par}
\vspace{8pt}
{\small\color{muted} Research manuscript \quad 16 December 2026}
\end{center}

\begin{abstract}
Let $A_0$ be a cube-full positive integer and $B_0$ a powerful (square-full) positive integer. Write $K=|A_0-B_0|>0$ and $X=\max(A_0,B_0)$. Assuming OpenAI's spectral height inequality with independent orders, we prove $X<\min(2^{88}K^{31.702},2^{84}K^{32.113})$ without a coprimality assumption. For coprime endpoints we assign each $p^\ell\parallel K$ the weight $(12-\ell)_++(36-\ell)_+$, including at $2$ and $3$. In this case $X<2^{84}K$ whenever $K$ is $15$-full. We use a degree-$48$ cover and one embedding of $\mathbb{Q}(\sqrt{3})$ to optimize the exponent for a family of first- and second-order local estimates.

For positive integers $x,y$ with $x^3\ne y^2$, our first bound with its exact exponent yields $|x^3-y^2|>0.146\,x^{0.094634}$, an explicit weak form of Hall's conjecture. For Pillai's equation we combine our bounds with Hotta's results and the tables of Bennett and Ghadermarzi. If two perfect powers with bases and exponents at least two differ by $K\ge2$, the larger satisfies $X<K^{71/2}$.

For $K=1$, combining $X<2^{84}$ with the searches of Jain and Cameron through $10^{31}$ recovers the conditional classification also obtained by DeLise in concurrent work. No powerful positive integer has a cube-full successor (Erd\H{o}s Problem \#366). In the reverse order the only pairs are $(8,9)$ and $(12167,12168)$. In particular, there are no consecutive cube-full positive integers.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 11N25. Secondary 11J86, 11G50, 11D75.\par
\smallskip\noindent\textit{Keywords.} Powerful numbers, cube-full integers, gaps between perfect powers, Hall's conjecture, Pillai's equation, Erd\H{o}s Problem \#366, spectral height inequalities.\par}

\section{The bounds}\label{sec:intro}
A positive integer is $r$-full if each of its prime factors occurs to exponent at least $r$. The cases $r=2,3$ are called powerful and cube-full. The integer $1$ belongs to both classes. Write $\rad K=\prod_{p\mid K}p$ and $t_+=\max(t,0)$.

\begin{thm}\label{th:main}
Assume the spectral input of Section~\ref{sec:input}. Let $A_0,B_0$ be distinct positive integers, $A_0$ cube-full and $B_0$ powerful. Set
\[
 K=|A_0-B_0|,\qquad X=\max(A_0,B_0),\qquad g=\gcd(A_0,B_0).
\]
Put
\[
 \rho_{\rm A}=3-\sqrt{40-72\sqrt{3/11}},\qquad
 \rho_{\rm B}=5-\sqrt{140/11}.
\]
For $(b,\beta)=(88,46/\rho_{\rm A})$ and $(84,46/\rho_{\rm B})$ we have
\begin{equation}\label{eq:main}
 X<2^b\max\{K,\ g(\rad K)^\beta\}\le 2^b K^\beta .
\end{equation}
If $g=1$, the sharper bound is
\begin{equation}\label{eq:cop}
 X<2^b\max\left\{K,\ 
       \prod_{p^\ell\parallel K}p^{\beta((12-\ell)_++(36-\ell)_+)/46}\right\}.
\end{equation}
\end{thm}

The exponents are $31.701042347\ldots$ and $32.112372978\ldots$, respectively. The smaller of the two bounds $2^bK^\beta$ comes from $b=84$ up to $K=846$ and from $b=88$ thereafter. For example, if $g=1$ and $K$ is $15$-full, then $X<2^{84}K$ by \eqref{eq:cop}, since $32.113\cdot21<46\cdot15$.

\newpage
\subsection*{Two applications}
\begin{cor}[Erd\H{o}s Problem \#366]\label{cor:neigh}
Assume the spectral input and either finite classification \cite{jain,cameron}. For $K=1$ the complete list of pairs $(A_0,B_0)$ is
\[
                         (8,9),\qquad (12167,12168).
\]
Thus no powerful positive integer has a cube-full successor. In particular, two consecutive positive integers cannot both be cube-full.
\end{cor}
\begin{proof}
The second bound gives $X<2^{84}<10^{31}$. Each computation tests the positive neighbours of every cube-full integer in this range. We have $8=2^3$, $9=3^2$, $12167=23^3$ and $12168=2^3\cdot3^2\cdot13^2$. Neither successor is cube-full.
\end{proof}

\begin{cor}[Perfect powers]\label{cor:pillai}
Assume the same spectral input. For positive integers $x,y$ with $x^3\ne y^2$,
\begin{equation}\label{eq:hall}
          |x^3-y^2|>2^{-88\rho_{\rm A}/46}x^{3\rho_{\rm A}/46}.
\end{equation}
Both bounds $X<2^bK^\beta$ hold for any two distinct perfect powers of bases and exponents at least two. Subject also to Hotta's R5 bound and small-gap table \cite{hotta}, and the tabulation of Bennett and Ghadermarzi \cite{bg}, these powers satisfy
\begin{equation}\label{eq:pure}
                              X<K^{71/2}\qquad(K\ge2).
\end{equation}
\end{cor}
\begin{proof}
Unless both powers are squares, one exponent is at least three. Two squares of larger value $u^2$ have gap at least $2u-1$. This proves the first assertions by \eqref{eq:main}.

For $K>10^7$ use $46/\rho_{\rm A}<31.71$ and $2^{88}<(10^7)^{3.79}$. For $2\le K\le101$ use \cite[Appendix]{hotta}. At $K=2$ the only pair is $(25,27)$, and otherwise $X<2^{39}<3^{35}$. For $102\le K\le10^7$ the R5 row of \cite[Proposition 9.1]{hotta} gives $X<2^{99}K^{15.74}<K^{71/2}$ if either exponent is at least five. The remaining powers are squares or cubes. Two cubes with larger value $u^3$ have gap at least $u^2$. In the mixed case write $K=|x^3-y^2|$. If $\sqrt x\le K$, then $x\le10^{14}$. Otherwise \cite[Section 5.3, Table 5]{bg} gives $x<10^{16}$. Hence $X<10^{48}+10^7<102^{35}$.
\end{proof}

\subsection*{Related work}
\begingroup\small
Erd\H{o}s \cite[p.~31]{erd} asked about two consecutive cube-full integers. Problem \#366 \cite{bloom} specifies the order powerful then cube-full. The reverse examples above were already known. In concurrent work DeLise \cite{delise} obtains the same conditional classification, with $A_0<2^{98.65}$. He uses Hotta's degree-$24$ cover and joint local estimates at $2$ and $3$. Both arguments depend on recent spectral estimates and external computations.

For arbitrary gaps Hotta \cite[Proposition 9.1]{hotta} gives $X<\min(2^{160}K^{44.63},2^{152}K^{45.07})$. The proof there already retains prime-by-prime losses, in particular $(6-\ell)_++(18-\ell)_+$ for $p\ge5$ dividing the gap but not the common factor. The smaller exponent in \eqref{eq:main} comes from increasing the number of simple targets from six to twelve and using two separated intervals of second-order measurements. This changes the cost of large prime powers as well. Neither valuation formula uniformly dominates the other.

We use the twelve directions and real quadratic field of OpenAI \cite[Section 15]{emw}. Pham \cite{pham,free} studies cyclotomic and dihedral covers with the first-order spectral input. Here the twelfth power is composed with the quartic in Hotta's map P. The resulting degree-$48$ cover uses a different balance between the twelve simple points and the poles. At $2$ and $3$ we use vanishing at two successive slots to control earlier and later readings, and we keep a joint gain even at positive target weight.

The constants in \eqref{eq:main} matter for the finite applications. For perspective, when $g=1$, the classical $abc$ inequality with an unspecified constant would give
\[
 X\ll_\eps \rad(A_0B_0 K)^{1+\eps}
       \le (X^{5/6}\rad K)^{1+\eps}.
\]
This gives $X\ll_\eta(\rad K)^{6+\eta}$ for every $\eta>0$ by choosing $\eps$ small enough. Such an estimate alone does not supply a cutoff for Corollary~\ref{cor:neigh}.

\endgroup
\newpage
\section{Reduction to coprime integers}\label{sec:reduce}
For arbitrary coprime positive integers $A,B$ with $C=A-B\ne0$ put $M=\max(A,B)$. Write
\[
      m=v_p(A),\qquad n=v_p(B),\qquad \ell=v_p(C).
\]
At most one is positive. Define
\begin{equation}\label{eq:W}
 W_p=
 \begin{cases}
       16(3-m)_+ & m>0,\\
       24(2-n)_+ & n>0,\\
       (12-\ell)_++(36-\ell)_+ & \ell>0,\\
       0&\text{otherwise}.
 \end{cases}
\end{equation}
\begin{prop}\label{prop:primitive}
Under the spectral input below, for either pair $(b,\beta)$ in Theorem~\ref{th:main},
\begin{equation}\label{eq:primitive}
       M\ge 2^b|C|\quad\Longrightarrow\quad
       M<2^b\prod_p p^{\beta W_p/46}.
\end{equation}
\end{prop}

\begin{proof}[Deduction of Theorem~\ref{th:main}]
Take $A=A_0/g$, $B=B_0/g$. If the hypothesis in \eqref{eq:primitive} fails, then $X<2^b K$. Otherwise multiply the right side by $g$. Every prime of positive weight divides $K$, since a reduced endpoint can lose the required multiplicity only at a divisor of $g$. All weights are at most $46$. For $p\mid g$, $v_p(K)\ge v_p(g)\ge2$, whence $v_p(g)+\beta\le\beta v_p(K)$. This proves both inequalities in \eqref{eq:main}. If $g=1$, only the third line of \eqref{eq:W} can contribute, giving \eqref{eq:cop}.
\end{proof}

The proof of Proposition~\ref{prop:primitive} occupies Sections~\ref{sec:input}--\ref{sec:end}. All logarithms are natural.

\section{Spectral input and the degree-48 cover}\label{sec:input}
We assume the independent-orders inequality of \cite[Theorem 10.2]{spec}, with its local frame, change of coefficients \cite[Lemma 10.3]{spec} and pivot rules. We give the specialization in detail. Only one of the two embeddings of the real quadratic field is tested. The charge for a target, the scalar contact and the different must all be computed with this convention.

\subsection{One selected embedding}
Let $F=\Q(\sqrt3)$, $\zeta=\exp(\pi i/6)$ and $E/\Q$ a finite Galois extension containing $F(\zeta)$ and all the points in use. For $v\mid p$ write $v(p)=1$ and $n_v=[E_v:\Q_p]/[E:\Q]$. On a nonzero row $x$ use the height
\[
 h([x])=\frac1{[E:\Q]}\sum_{\sigma:E\hookrightarrow\C}\log\|\sigma x\|_\sigma
          -\sum_{p,v\mid p}n_v\log p\min_i v(x_i).
\]
The squared norm is given by the positive definite matrix
\[
       Q_\sigma=\begin{pmatrix}2&\sigma(\sqrt3)\\\sigma(\sqrt3)&2\end{pmatrix}.
\]
The determinant is one. The metric depends only on $\sigma|_F$ and is compatible with complex conjugation.

Put $dR(z)=dz/z^2$. The order $o(z)$ is one on $[1,11)$, raised to two on the set $J$ below, and zero elsewhere. We will use two profiles.
\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Profile & $J$ & $b$ & $\beta$\\
\midrule
A & $[1+\rho_{\rm A},7-\rho_{\rm A})\ \cup\ [5+\rho_{\rm A},11-\rho_{\rm A})$ & 88&$46/\rho_{\rm A}$\\
B & $[1+\rho_{\rm B},11-\rho_{\rm B})$ & 84&$46/\rho_{\rm B}$\\
\bottomrule
\end{tabular}
\end{center}
Define
\[
 R=\int o\dR,\qquad L_o=\int o(z)\frac{dz}{z},\qquad
 \lambda=\frac1R\int_J dR,\qquad
 \int o^2\dR=(1+2\lambda)R .
\]
For a fixed mark $P\in\PP^1(E)$, a target $\alpha_v\in\PP^1(F)$ and a nonnegative weight $w_v\log p$, let $\cV_v(P)$ be the pivot integral over $F$ in \cite[Section 10.2]{spec}, divided by $\log p$, with only the identity embedding of $F$ selected. It is taken \emph{before} the two corrections in the relative gain. We recall its construction in Section~\ref{sec:local}. The weights have finite support.

Write $\mathcal C(o)$ for the same-mark term of \cite[Section 2.1]{spec} and $\mathcal D_+(o)$ for the reflected term with positive sign. Put
\begin{align}
 \mathcal S(o)&=\tfrac12\sum_{(p,q)\in\mathcal P}\log p
          \int o(z)o(z/q)\dR(z),\qquad
 \mathcal P=\{(2,2),(2,4),(2,8),(3,3),(3,9)\},\label{eq:scalar}\\
 R\Phi&=\tfrac12\big(\mathcal C(o)+\mathcal D_+(o)+\mathcal S(o)\big)
         +\tfrac14\log(\sqrt{12})\int o^2\dR.\label{eq:phi}
\end{align}
Appendix~\ref{sec:num} gives finite formulas for these integrals.

\begin{lem}[Spectral comparison]\label{lem:spec}
If $P\notin\PP^1(F)$ and every flag of positive weight has height $\tfrac12\log2$, then
\begin{equation}\label{eq:spec}
 \sum_{p,v\mid p} n_v\log p\,\big(\cV_v(P)-2w_v h(\alpha_v)\big)
             \le R\,h(P)+R\Phi.
\end{equation}
\end{lem}
\begin{proof}
First impose the stability condition of \cite[Section 10.1]{spec}. For $g'\in\Gal(E/\Q)$ fixing $F$, take order $o$ and line $(g')^{-1}P$, so the evaluated line is always $P$. Use order zero for the other automorphisms. Every complex conjugation fixes $F$ pointwise. The orders themselves are admissible envelopes, constant on each side of each component. Use a separate class at each active automorphism, with the same line at every active frequency there. The diagonal and same-automorphism interactions give $\mathcal C(o)$. Conjugate pairs contribute at most $\mathcal D_+(o)$ with the same normalization. Each active line has height $h(P)$, by reindexing embeddings fixing the restriction to $F$.

Multiply the inequality of \cite[Theorem 10.2]{spec} by two. Half the automorphisms are active, and \cite[Lemma 10.3]{spec} evaluates the gains in the frame over $F$. This leaves $\cV_v$ with coefficient one and the target charge with coefficient two. The correction for the different is $\tfrac14\log(\sqrt{12})\int o^2\dR$, since the normalized different valuations at $2,3$ are $1,1/2$ and vanish elsewhere.

For the selected embedding, shifts differing by $j>0$ share a component precisely when the residue degree divides $j$. The scalar contact in units of the higher slot is $1/e_p$, with $e_p$ the ramification index in $F$. Only powers $p^j<11$ can occur. The primes $5,7$ are inert, whereas $2,3$ are ramified with $e_p=2$ and residue degree one. Thus the scalar contact is exactly \eqref{eq:scalar}, of which half enters \eqref{eq:phi}. This proves the stable case. We have used the embedding-dependent metrics allowed in Theorem 10.2.

\emph{Removal of stability.} With identity metrics and the same orders, test one coordinate line against the other with total flag mass $R/2$. The data are stable, both heights vanish and the marked coordinate has the negative shift. Its scalar pivot sum is the contact minus $R L_o/4$. Consequently
\begin{equation}\label{eq:stability}
                      \mathcal S(o)-R L_o/4\le R\Phi .
\end{equation}
For the original data the marks distribute mass $R/2$ over at least two conjugates over $F$. None is a flag. Instability therefore occurs only on a flag $\alpha$, with mass $W_1$ exceeding the mass $W_2$ of the other flags by more than $R/2$. Here each flag contributes mass $n_vw_v\log p$.

Use the column dual to the second flag row wherever the target is $\alpha$. Its coefficient has valuation equal to the determinant contact between primitive rows for $P$ and $\alpha$. Elsewhere use a column with unit coefficient. To give an upper bound for each pivot multiply that column by one kernel generator for each earlier reading. The factors at its own slot cancel on division, and the other factors contribute at most the full scalar contact in total, as in \cite[Section 3.2]{spec}. By the product formula and the determinant bound for a metric of determinant one, the sum of determinant contacts, weighted by $n_v\log p$, is at most $h(P)+h(\alpha)$. Therefore
\[
 \sum_{p,v\mid p} n_v\log p\,\cV_v(P)
 \le R(h(P)+h(\alpha))+\mathcal S(o)-(W_1-W_2)L_o/2 .
\]
Since $2W_1>R$ and all charged heights are $\tfrac12\log2$, the total doubled charge exceeds $R h(\alpha)$. Apply \eqref{eq:stability} to conclude.
\end{proof}

\subsection{Summing over the fibre}
Assume $M\ge2^b|C|$ as in Proposition~\ref{prop:primitive}. Put $H=\log M$, $y=A/C$, $Y=2^b-1$. Then $|y|\ge Y$ and $\log A\ge H-1/Y$. Take the $48$ roots $U$ of
\begin{equation}\label{eq:fibre}
 \mathcal F(U)=C(T-1)(T-9)^3+64AT^3=0,\qquad T=U^{12}.
\end{equation}
The branch values of $y=-(T-1)(T-9)^3/(64T^3)$ are $0,1,\infty$ as follows by differentiation and
\begin{equation}\label{eq:sq}
        (T-1)(T-9)^3+64T^3=(T^2+18T-27)^2 .
\end{equation}
Thus the roots are distinct and nonzero. The content of $\mathcal F$ is $c_{\mathcal F}=\gcd(C,64)$, taken positive.

Use the marks and targets
\[
         P_U=[\zeta-\zeta^{-1}U:U-1],\qquad
         P_\omega=[\zeta-\zeta^{-1}\omega:\omega-1]\quad(\omega^{12}=1).
\]
The coordinate matrix has unit determinant $\zeta-\zeta^{-1}=i$ and integral entries. Indeed, for row $(x,y')$ the squared norm is the sum of the squared absolute values of the images of $x+\zeta y'$ and $x+\zeta^{-1}y'$. For the displayed rows this gives $1+|\sigma U|^2$ and $2$, respectively. Complex conjugation acts on the parameter as $U\mapsto1/\bar U$. The targets belong to $\PP^1(F)$ and have height $\tfrac12\log 2$. No mark is real, since $|U|=1$ would imply $64|y|\le2000$. These coordinates are equivalent to the split coordinates in \cite[Section 15.2]{emw}.

Let $\mathfrak m(\mathcal F)$ be logarithmic Mahler measure. Summing the heights gives
\begin{equation}\label{eq:height}
 \sum_U h(P_U)=\mathfrak m(\mathcal F)-\log c_{\mathcal F}
       +\tfrac12\sum_U\log(1+\min(|T|,|T|^{-1})^{1/6}).
\end{equation}
Indeed, each embedding permutes the roots, the matrix preserves finite sup norms, and the height formula for the primitive polynomial follows by factoring and using Gauss's lemma.

On $|T|=1$ the term $64AT^3$ dominates the other summand. By Rouch\'e's theorem three $T$-roots have modulus below one and one has modulus above one. For an inner root, $|T|^3\le2000/(64Y)<10^{-9}$, and substituting $|T|<10^{-3}$ back gives $|T|^3\le12/Y$. For the outer root $|T|^{-1}\le32/Y$ by the reciprocal estimate. The unit-circle bound gives $\mathfrak m(\mathcal F)\le\log(64M+2000|C|)$.

For each $U,v$ let
\[
         G_v(U)=\frac{\cV_v(P_U)-w_v\log 2}{R}.
\]
We choose the weights separately for each mark. Summing Lemma~\ref{lem:spec} and using \eqref{eq:height} now yields
\begin{align}
 \sum_{p,v\mid p}n_v\log p\sum_U G_v(U)+\log c_{\mathcal F}
       &\le H+\log64+48\Phi+E_b,\label{eq:global}\\
 E_b&=18(12/Y)^{1/18}+6(32/Y)^{1/6}+32\cdot2^{-b}.\notag
\end{align}
The pivot integrals on the left still include \emph{all} kernel conditions. The right side already pays the full scalar correction.

\section{Joint estimates in the local frame}\label{sec:local}
We recall the conventions of \cite[Sections 2.1--2.3, 6.2, 10.2]{spec}. All local valuations in the proof are divided by $\log p$, so $v(p)=1$. Write $z=p^i u$ with $1\le u<p$. The active indices $i$ form a list starting at zero, called slots. The slot order $j_i=o(p^iu)$ is one or two. The weight of each pivot in the list is $p^{-i}$. Integrating this weighted sum against $du/u^2$ gives $\cV_v$. Equivalently a contribution at $z$ is integrated against $dz/z^2$.

The ring in this frame is $A_{\rm inf}\otimes_\Z\cO_F$, where $A_{\rm inf}=W(\cO_{\C_p^\flat})$. Restrict to the component of the evaluation in use. Write $\theta_i$ for Fontaine evaluation after the $i$th Frobenius on the first factor and the selected embedding on the second. Let $\xi_i$ generate its kernel on this component. Use bracket lifts $\langle t\rangle_i$ at slot $i$, transported by inverse Frobenius from slot zero, so $\theta_i\langle t\rangle_i=t$. At $p=2,3$ all slots are on one component. With $r=1/2$, for $i\ne k$ one has
\begin{equation}\label{eq:rules}
 v(\theta_k\xi_i)=r\min(1,p^{k-i}),\qquad
 v(\theta_k\langle t\rangle_i)=p^{k-i}v(t).
\end{equation}
At an unramified prime the first formula on a common component uses $r=1$.

In an integral flag basis write the mark as $(1,t)$ with $v(t)\ge0$. We may rescale a primitive row by a unit. Modulo $\xi_i^2$ write its algebraic coordinate lift as $\wt t=\langle t\rangle_i+\xi_i Z_i$. Put $\partial_F t=\theta_i Z_i$, using compatible transports. This first coefficient is defined modulo $t\cO_{\C_p}$ and bounds at most $v(t)$ are intrinsic. The algebraic lift is the unique lift of the algebraic number in the thickening after inverting $p$.

Choose a unimodular basis over $\cO_F\otimes\Z_p$ whose first row represents the flag on the relevant factor. At base frequency $u$ the two input coordinates are shifted by brackets of valuations $\pm uw_v/2$, respectively. At slot $i$ these valuations are $\pm zw_v/2$. Evaluate the marked row on a shifted column and take $\theta_i$ for the first layer. On its kernel divide by $\xi_i$ before evaluating the second layer. Each pivot is the minimum output valuation on the kernel of all previous readings. We may choose any interleaving respecting layer order, and may drop earlier conditions for a lower bound. The formulas for shifts in the value group extend by continuity.

\subsection{Isolated readings and positive weights}
For $v(t)\ge c$ and $v(\partial_F t)\ge d$ with $d\le c$, the isolated sums at $x=zw_v$ are bounded below by
\begin{equation}\label{eq:isolated}
 I_1(x;c,d)=\min(x/2,c-x/2),\qquad
 I_2(x;c,d)=\min(x,d,2c-x).
\end{equation}
Indeed, choose the column with smaller constant valuation $a=\min(x/2,v(t)-x/2)$. Use the quotient of the constant brackets to eliminate the other entry. This quotient is integral by the choice of column. In the first-layer kernel the chosen column multiplied by $\xi_i$ contributes valuation $a$ to the second layer. The eliminated column gives $v(\partial_F t)-a$. Thus the sum is $\min(2a,v(\partial_F t))$, as in \cite[Lemma 2.4]{spec}. The same argument works on the selected component over $F$.

For $0\le d\le1$ put
\begin{equation}\label{eq:s}
 s_d=\frac{12}{R}\left(\int I_{o(z)}(z/6;1,d)\dR(z)-\frac{\log2}{6}\right),
                 \qquad s=s_{2/3},
\end{equation}
where integrals of the isolated sums are over $[1,11)$. At twelve targets of contact $c$ and coefficient bound $cd$, weight $c/6$ gives at least $c s_d$ in total. This uses homogeneity and the target charge in $G_v$. Reducing a coefficient bound by $a\ge0$ loses at most $\lambda a$ per mark, since only order two can be affected.

\begin{lem}[Positive weight at a ramified prime]\label{lem:positive}
Let $p=2$ or $3$, $v(t)=c\ge1$, $v(\partial_F t)\ge c-1/2$, $w_v=c/6$. Pair a first slot of order one at $z/p$ with the next slot at $z\le6$. If the latter has order two and $c-cz/(6p)\ge1/(2p)$, its sum gains at least $1/2$ over \eqref{eq:isolated} with $d=c-1/2$. For order one the same gain holds if $c-cz/6\ge1/2$.
\end{lem}
\begin{proof}
Write $x=cz/6$ and $A_1,A_2$ for the unshifted integral column entries. In the kernel at $z/p$, the first entry has evaluation of valuation at least $c-x/p$. Subtracting its bracket and applying \eqref{eq:rules} shows that its evaluation at $z$ has valuation at least $1/2$. This improves the first pivot at $z$ by at least $\min(1/2,c-x)$ over $x/2$.

On vanishing of that higher first reading, the evaluation of $A_2$ has valuation at least $(1/2-c+x)_+$. Since $x\le c$, the first column eliminates the second in the isolated calculation. After division the two terms have valuations at least $x/2$ and
\[
                 c-1/2-x/2+(1/2-c+x)_+\ge x/2 .
\]
The sum is at least $x+\min(1/2,c-x)=I_2(x;c,c-1/2)+1/2$.
\end{proof}

We apply this lemma to the first two slots only. At $2$ take $2\le z<4$ and $c\ge1$. The upper slot has order one only for $z<3$, so the contact condition of the lemma holds. At $3$ take $3\le z<q$, where $q$ is the smaller of $6$ and the right endpoint of the first order-two interval. All the lower slots have order one, and all the upper slots used at $3$ have order two. The extra amounts for twelve marks, after dividing by $R$, are
\begin{equation}\label{eq:J}
             J_2=\frac6R(1/2-1/4),\qquad J_3=\frac6R(1/3-1/q).
\end{equation}

\subsection{Zero weight and successive kernels}\label{sec:joint}
Throughout this subsection $p=2$ or $3$, $r=1/2$, $w_v=0$. We need a gain valid for a whole list $(j_0,\ldots,j_k)$, including four-slot lists at $2$. A bound for two slots cannot simply be added over overlapping pairs.

For an integral input $X$ write $v_i(X)=v(\theta_i X)$. Subtracting $\langle\theta_iX\rangle_i$ and using \eqref{eq:rules} gives
\begin{equation}\label{eq:single}
            v_a(X)\ge\min\{r,rp^{a-i},p^{a-i}v_i(X)\}\qquad(a\ne i).
\end{equation}
Two known evaluations give more.
\begin{lem}\label{lem:double}
If $v_h(X),v_{h+1}(X)\ge y\ge0$, then
\begin{align*}
   v_i(X)&\ge p^{i-h}f(y) \quad(i<h),
       & f(y)&=\min\{y,r+(y-r)/p,r+r/p\},\\
   v_i(X)&\ge\min(2r,y)\quad(i>h+1).
\end{align*}
\end{lem}
\begin{proof}
For $y\le r$ use \eqref{eq:single}. Otherwise write
$X=\langle\theta_hX\rangle_h+\xi_h Z$. At $h+1$ we obtain $v_{h+1}(Z)\ge y-r$. For $i<h$ the second term then has valuation at least $p^{i-h}(r+\min(r,y-r)/p)$ by \eqref{eq:single}. For $i>h+1$ it has valuation at least $r+\min(r,p^{i-h-1}(y-r))$. The bracket term has valuation at least $p^{i-h}y$ in both cases.
\end{proof}

Suppose $v(t)\ge c\ge0$ and $v(\partial_F t)\ge-D$ with $D\ge0$. Put $e=\max(0,-v(\partial_F t))$, taking $e=0$ for a zero coefficient. For each list define a saving $Q_p(c,D;u)$ relative to the isolated bounds $0,-D$ for the first and second layers. Here $u$ determines the list. If all orders equal one, set
\[
       Q_p(c,D;u)=\min(r,c)\sum_{i=1}^k p^{-i}.
\]
Otherwise let $h$ be the first index of order two. Say that a pair is available if $j_{h+1}=2$ with $h+1\le k$. Use $f$ of Lemma~\ref{lem:double} if a pair is available and $f(y)=\min(y,r)$ otherwise.

For $0\le a\le D$ form
\begin{align}
 Q(a)={}&(D-a)\sum_{j_i=2}p^{-i}
       +\mathbf1_{h>0}\,p^{-h} f(c+a) \notag\\
       &+\sum_{1\le i<h} p^{-i}\min\{r,c+p^{i-h}\min(r,a)\}
       +\sum_{i>h}p^{-i}q_i(a),\label{eq:Q}\\
 q_i(a)={}&
 \begin{cases}
   \min(2r,c+a)+(j_i-1)\min(2r,a)
      &\text{if a pair is available and } i>h+1,\\
   \min(r,c+p^{i-h}a)+(j_i-1)\min(r,a)&\text{otherwise}.
 \end{cases}\notag
\end{align}
Set $Q_p(c,D;u)=\min(Q(0),Q(D))$ and define the loss per mark by
\begin{equation}\label{eq:loss}
   L_p(c,D)=\lambda D-\frac1R\int_1^p Q_p(c,D;u)\frac{du}{u^2}.
\end{equation}
A negative loss is allowed.

\begin{lem}\label{lem:joint}
At zero weight $G_v(U)\ge-L_p(c,D)$. Increasing $D$ by $a\ge0$ increases the loss by at most $\lambda a$.
\end{lem}
\begin{proof}
Write the column as $(A_1,A_2)^{\mathsf T}$. When the first layer at $i$ vanishes,
\[
 A_1+\langle t\rangle_i A_2=\xi_i Z,\qquad
 \text{second reading}=\theta_i Z+(\partial_F t)\theta_i A_2 .
\]
The isolated bounds are $0,-e$. Vanishing of both layers forces
\begin{equation}\label{eq:vanish}
                  v_i(A_2)\ge e,\qquad v_i(A_1)\ge c+e.
\end{equation}
Indeed, a smaller valuation of the second entry would force a nonintegral term to cancel an integral one. If $v_i(A_2)\ge x$ is already forced, the second pivot is at least $\min(0,x-e)$.

For all orders one, read slot zero first. Then $v_0(A_1)\ge c$, giving the stated saving by \eqref{eq:single}. Otherwise read both layers at $h$ first, and both at $h+1$ next if the pair is available. At $i>h$, propagation from \eqref{eq:vanish} gives a first pivot at least $\min(r,c+p^{i-h}e)$ and an improvement of at least $\min(r,e)$ over $-e$ on a second layer. This applies in particular at $h+1$. After the two slots vanish, Lemma~\ref{lem:double} improves these two quantities to $\min(2r,c+e)$ and $\min(2r,e)$ for $i>h+1$.

If $h>0$, now read slot zero. Its pivot is at least $p^{-h}f(c+e)$ by applying the propagation bounds to the two entries separately. Here $f$ is nondecreasing and $1$-Lipschitz, so $c+p^{-h}f(e)\ge p^{-h}f(c+e)$. For $0<i<h$, the vanishing at zero gives $v_0(A_1)\ge c+v_0(A_2)$, with $v_0(A_2)\ge p^{-h}\min(r,e)$. Use \eqref{eq:single} from zero on $A_1$ and from $h$ on $A_2$. The resulting lower bound is the first sum on the second line of \eqref{eq:Q}. Read any as yet unread higher slots using the bounds above.

The change from $-D$ to $-e$ is counted exactly once on every order-two slot. Thus the saving is at least $Q(e)$. This function is concave on $[0,D]$, so the smaller endpoint bound suffices. Integrating gives \eqref{eq:loss}. Both $Q(0)$ and $Q(D)$ are nondecreasing in $D$, proving the last assertion.
\end{proof}

\section{Local data for the quartic}\label{sec:places}
For every place $v\mid p$ our aim is
\begin{equation}\label{eq:local}
            s m-\sum_U G_v(U)-v(c_{\mathcal F})\le b_p+\lambda W_p ,
\end{equation}
where $b_p=0$ for $p\ge5$. The constants $b_2,b_3$ depend on the profile. We give the local estimates in terms of $s_d,J_p,L_p$ before making numerical substitutions. In particular, the use of $s$ on the left is the same at every prime.

\subsection{First coefficients}
We detail the passage from the quartic calculations of \cite[Sections 8--9]{hotta} to the twelfth root and the relative frame. Let $\partial$ denote the absolute first coefficient over $\Q_p$ and $\cL(x)=\partial x/x$ for $x\ne0$, with compatible brackets. The product rule for logarithmic coefficients holds modulo integral error. For integral sums the additive error in the first coefficient is integral, since two integral lifts of the same element differ by a multiple of the kernel generator. We use the additive rule only before division by a unit or with its error included. For rational $p$-adic $x$ we have $v(\cL(x))\ge-1$, and $v(\cL(x))\ge0$ for a unit.

More generally, if $x$ lies in a local field of absolute ramification index $e_0$, then
\begin{equation}\label{eq:wild}
                 v(\cL(x))\ge-1-v_p(e_0).
\end{equation}
To see this, take a uniformizer $\pi$ with Eisenstein polynomial $P$ over the unramified part. The valuations of the nonzero terms of $P'(\pi)$ have distinct fractional parts. The leading term gives $v(P'(\pi))\le v_p(e_0)+1-1/e_0$. Differentiating the equation modulo integral error gives $v(\partial\pi)\ge-v(P'(\pi))$. Expanding integral elements in the power basis bounds the coefficients of units, and separating the uniformizer power gives \eqref{eq:wild}. The field here need contain only $x$.

On passing from the absolute to the selected local frame, the first coefficient for the same bracket is multiplied by an element of valuation
\[
                 \delta_2=1,\quad \delta_3=1/2,\quad
                 \delta_p=0\ \ (p\ge5).
\]
Indeed this multiplier is the evaluated ratio of the absolute to the relative kernel generator, by \cite[Section 10.2, proof of Lemma 10.3]{spec}. The quadratic extension $F(\zeta)/F$ is unramified at all finite places since the basis $1,\zeta$ has discriminant $-1$ over $F$. Integral entries unramified over the local coefficient field have integral relative first coefficient. A fractional linear change with such integral coefficients and unit denominator preserves a nonpositive coefficient bound. Thus if $U_*$ is an integral choice of $U,1/U$, a zero-weight chart admits the bound
\begin{equation}\label{eq:D}
 D=\max\{0,-v(\partial U_*)-\delta_p\},
\end{equation}
or any larger value. This includes subtraction of a target direction in the integral flag basis. For a coordinate unramified over $F_v$ of valuation $c$ the relative coefficient has valuation at least $c-1/e_p$ by \cite[Section 15.4, transfer of first-order bounds]{emw}. This also follows by separating the uniformizer and the unramified unit in the relative frame.

\subsection{Primes at least five}
Replacing the sixth power in \cite[Section 8]{hotta} by a twelfth power gives the following list for \eqref{eq:fibre}. There are twelve simple points $U=\omega$ over $y=0$. The other indices over $0,1,\infty$ are respectively twelve threes, twenty-four twos, and $12,36$. The indices follow from \eqref{eq:fibre} and \eqref{eq:sq}. The centres stay distinct in reduction at $p\ge5$ by these factorizations, and all ramification is tame there.

For a branch parameter of valuation $a>0$ at a centre of index $e_0$, the $e_0$ roots have depth $a/e_0$ after subtracting the unramified centre, using a reciprocal chart at infinity. Indeed a unit factor has an $e_0$th root after an unramified enlargement, so a local parameter can be taken to its $e_0$th power. By \eqref{eq:wild} and the isolated estimate, the total zero-weight loss is at most $\lambda(e_0-a)_+$. Away from the branch residues the roots are unramified and give no loss.

For $m>0$ the simple points have contact $m$ with the targets and first coefficient bound $m-1$. The flag coordinate has precisely this contact by the unit determinant. Use $w_v=m/6$ on these twelve marks. Compared to $sm$, their loss is at most $12\lambda(1-m/3)_+$. The twelve triple centres cost at most $12\lambda(3-m)_+$. Together they give the first line of \eqref{eq:W}. The remaining cases follow from the indices above. This proves \eqref{eq:local} at $p\ge5$.

\subsection{The place above two}\label{sec:two}
Set $V=T-1$ and $t_0=v(V)$. We record upper bounds on the whole left side of \eqref{eq:local} before subtracting $\lambda W_2$. Write $a(c,D)=L_2(c,D)$. We use positive weights only for $m=6$ and on the twelve simple roots for $m\ge7$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Upper bound at $2$\\
\midrule
$n\ge2$ & $48a(3/8,1)$\\
$m=3$ & $3s+48a(1/2,1/2)$\\
$4\le m\le5$ & $5s+48a(1/2,0)$\\
$m=6$ & $6s-4s_{1/2}-4J_2$\\
$m\ge7$ & $5s+36a(1/2,0)-J_2$\\
\addlinespace
$m=1$ & $s+48a(7/16,3/2)$\\
$m=2$ & $2s+48a(1/2,1)$\\
$n=1$ & $48a(3/8,3/2)$\\
$\ell=1$ & $48a(5/16,2)-1$\\
$2\le\ell\le5$ & $48a(0,2)-\ell$\\
$\ell\ge6$ & $12a(0,3/2)+36a(0,7/6)-6+\lambda W_2$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Unit roots and contact.}
When $v(y)\ge0$ all $T$ are units. For $0\le m\le6$ with $\ell=0$,
\[
                t_0=v(V-8)=(6+m)/4 .
\]
Indeed $v(V)+3v(V-8)=6+m$, and unequal valuations would force the smaller to be three and the sum to exceed twelve. For $1\le\ell<6$ the same formula holds with $-\ell$ in place of $m$. When $t_0\le2$ the product $U^{12}-1=\prod_{\omega^{12}=1}(U-\omega)$ gives contact at least $t_0/4$ with a twelfth root of unity. In a given residue class there are four such roots, separated at depths $1/2$ and $1$. For $t_0\ge2$ some contact is at least $1/2$. This transfers to the flag coordinate at $P_\omega$ by the unit determinant.

\paragraph{Positive orders up to six.}
Write $W=8/V$ and use
\[
 y=-\frac{V^4(1-W)^3}{64(1+V)^3},\qquad
 4+\frac{3W}{1-W}-\frac{3V}{1+V}
       =\frac{V^2+20V-8}{V(1-W)(1+V)} .
\]
The second expression is the coefficient of $\cL(V)$ after logarithmic differentiation. The other terms have valuation at least $-1$. The numerator has valuation three for $t_0>3/2$, so $v(\cL(V))\ge t_0-4$. When $m=1,2$, use $T=1+V$ and $U^{12}=T$. Division by $12$ costs two and the relative change restores one, giving $D=3/2,1$ respectively.

For $3\le m\le6$ choose the sign for which $Z=\pm U^6-1$ has valuation $t_0-1>1$. In $V=2Z(1+Z/2)$ the coefficient of $\cL(Z)$ is $2(1+Z)/(2+Z)$, a unit. Hence $v(\cL(Z))\ge t_0-4$. Using $U^6=\pm(1+Z)$ and restoring one for the relative coefficient permits $D=(5-2t_0)_+$.

For $m=6$ one can do better. Put $D'=V/8$. The equation
\[
             D'(D'-1)^3=-(y/64)(1+8D')^3
\]
has simple reduction at every root, since $D'$ and $D'-1$ are units and the derivative on the left reduces to $(D'-1)^2$. Thus $D'$ is unramified over $\Q_2$. The equation $((1+2z)^{12}-1)/8=D'$ reduces to $z+z^2=\overline{D'}$. It has a simple root in an unramified extension. Multiplication by twelfth roots of unity now gives all twelve roots over each $T$, with unramified flag coordinates over the local coefficient field of contact one. Apply $s_{1/2}$ and $J_2$ to each of the four groups.

\paragraph{Larger positive orders.}
For $m\ge7$ substitution $V=2^{m-3}u$ gives a simple unit root in $\Q_2$ by Hensel lifting. The other three roots have $v(V)=3$ and $v(T-9)=1+m/3>3$. For them put $Z'=T-9$. Factoring $8+Z'$ as $8(1+Z'/8)$ in
\[
                y=-(8+Z')Z'^3/(64(9+Z')^3)
\]
gives a unit coefficient $3+Z'/(8+Z')-3Z'/(9+Z')$ of $\cL(Z')$. Thus $v(\cL(Z')),v(\cL(V))\ge-1$. Using $Z$ as above now gives $D=0$.

At the simple root, $v(T-1)=m-3\ge4$, so $T$ has a twelfth root near one in $\Q_2$ with contact $c=m-5$. This follows by substituting $1+2^c u$ and dividing the equation by $2^{c+2}$. The twelve resulting roots give unramified flag coordinates over the local coefficient field, of contact $c\ge2$. Use $s_{2/3}$ and \eqref{eq:J} to obtain a gain of at least $(m-5)s+J_2$.

\paragraph{Positive order of $B$.}
Here $t_0=3/2$. To handle cancellation in $V^2+20V-8$ use the identity of \cite[Section 9.5]{hotta}
\[
         Z_0=V^2/8+5V/2-1,\qquad Z_0^2=(1-y)T^3 .
\]
Thus $v(Z_0)=n/2$. Compare the derivative of the integral sum for $Z_0$ with $(Z_0/2)(\cL(1-y)+3\cL(T))$. In $\cL(T)$ replace the derivative of $T$ by that of $V$ modulo integral error. The coefficient of $\cL(V)$ is
\[
          V^2/4+5V/2-3Z_0V/(2T).
\]
Its terms have valuations $1,1/2,1/2+n/2$. All remaining terms have valuation at least $\min(-1,n/2-2)$, including the error multiplied by $Z_0/2$. Hence $v(\partial V)\ge\min(0,n/2-1)$. Passing to $U$ gives $D=1$ for $n\ge2$ and $D=3/2$ for $n=1$.

\paragraph{Poles.}
For $\ell<6$ the coefficient of $\cL(V)$ above has valuation $t_0$ because $t_0<3/2$. Thus $v(\partial V)\ge-1$ and $D=2$ suffices. For $\ell=6$ the reduction $T^4+T^3+1$ is separable, so $D=2$ still suffices. When $\ell>6$, one root has $v(T)=6-\ell$ and three have $v(T)=(\ell-6)/3$. These valuations follow from the equation and the valuation zero of the product. The logarithmic coefficient of $T$ in the small-root equation is $T/(T-1)+3T/(T-9)-3$, a unit. At the large root use the reciprocal equation, also with unit coefficient. Thus $v(\cL(T))\ge-1$. Passing to $U_*$ permits
\[
           D=(2-v(U_*))_+,\qquad
           v(U_*)=(\ell-6)/j\quad(j=12,36)
\]
on the respective groups of $j$ roots. For $\ell\ge6$ the two bounds for $D$ are at most $3/2+(12-\ell)_+/12$ and $7/6+(36-\ell)_+/36$. Apply Lemma~\ref{lem:joint} and subtract $v(c_{\mathcal F})=\min(6,\ell)$ once. This proves the table.

\subsection{The place above three}\label{sec:three}
Here the coordinate matrix still has unit determinant, and $v(c_{\mathcal F})=0$. Write $d(D)=L_3(0,D)$. We use no proximity estimate on the zero-weight charts. The bounds on the left of \eqref{eq:local} are
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Upper bound at $3$\\
\midrule
$m=n=\ell=0$ & $12d(1/2)+36d(4/3)$\\
$n\ge2$ & $48d(9/8)$\\
$m\ge3$ & $3s-2s_{3/4}+36d(4/3)-J_3$\\
\addlinespace
$m=1$ & $s+12d(1/2)+36d(2)$\\
$m=2$ & $2s-s_{1/2}+36d(5/3)-J_3$\\
$n=1$ & $12d(17/12)+36d(61/36)$\\
$\ell\ge1$ & $12d(1/2)+36d(4/3)+\lambda W_3$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Positive order of $A$.}
Write
\[
       y=(1-T)(1-9/T)^3/64 .
\]
There is one simple root near one with $v(T-1)=m$, rational over $\Q_3$. The other three have $T=9(1+Z)$ with $v(Z)=m/3$. Indeed a valuation strictly between zero and two would give $y\equiv1$ and a valuation above two gives a pole. At the latter three roots use
\[
          y=\frac{(1-9(1+Z))Z^3}{64(1+Z)^3}.
\]
The coefficient of $\cL(Z)$ is $3-3Z/(1+Z)-9Z/(1-9(1+Z))$, of valuation one. Hence $v(\cL(Z))\ge-2$ and $v(\cL(1+Z))\ge\min(0,m/3-2)$. Including $9$ gives $v(\cL(T))\ge\min(-1,m/3-2)$. Since $v(U)=1/6$ and division by $12$ costs one at $3$, \eqref{eq:D} permits $D=2,5/3,4/3$ for $m=1,2,\ge3$ respectively.

At the simple root $T$ is a rational local unit, hence $D=1/2$ is available for $m=1$. When $m\ge2$ substitute $1+3^{m-1}u$ for $U$ and divide $U^{12}-T$ by $3^m$. The reduction is linear with unit slope. The twelve roots give unramified coordinates over the local coefficient field of contact $c=m-1$, with relative coefficient bound $c-1/2$. Use weight $c/6$. At $m=2$ this gives $s_{1/2}+J_3$. For $m\ge3$, the gain is at least
\[
            c s_{3/4}+J_3\ge(m-3)s+2s_{3/4}+J_3
\]
since $c-1/2\ge3c/4$ and $s_{3/4}\ge s$.

\paragraph{All three units.}
Here $y\equiv-1$. The simple $T$-root reducing to $-1$ is a rational local unit, giving $D=1/2$. Each other root has $T=9W$ with $W,W-1$ units. The coefficient of $\cL(W)$ is $3/(W-1)-9W/(1-9W)$ of valuation one. The rational unit $y$ has integral logarithmic coefficient, so $v(\cL(W))\ge-1$. Thus $D=4/3$ as above.

\paragraph{Positive order of $B$.}
Now $t_0=v(T)>0$. By \eqref{eq:sq},
\[
        1-y=(T^2+18T-27)^2/(64T^3).
\]
For $t_0<3/2$ this gives $n=t_0$, and for $t_0>3/2$ it gives $n=6-3t_0$. Equality $t_0=3/2$ implies $n\ge3/2$.

For $n\ge2$ every root has $t_0=3/2$. The ramification index of $\Q_3(T)$ is even and at most four, hence tame. This remains true after adjoining $\sqrt{27}$. Put $Z=T/\sqrt{27}$. Then
\[
         v(Z^2-1)\ge\min(n/2-3/4,1/2)\ge1/4 .
\]
Subtract the nearer sign from $Z$ and apply \eqref{eq:wild} to get $v(\partial Z)\ge-3/4$. The logarithmic coefficient of $\sqrt{27}$ is integral because twice it equals $3\cL(3)$ modulo integral error. Thus $v(\cL(U))\ge-7/4$. As $v(U)=1/8$, this gives $D=9/8$.

For $n=1$ the product of the four $T$-roots has valuation six, so there is one with $t_0=1$ and three with $t_0=5/3$. In the first case use
\[
          1-y=T(1+18/T-27/T^2)^2/64 .
\]
Both correction terms have positive valuation. The coefficient of $\cL(T)$ is a unit, so $v(\cL(T))\ge-1$. In the second case set $a'=T^2/27$, $b'=2T/3$. Factoring $-27$ out of $T^2+18T-27$ gives coefficient
\[
                    -3-\frac{2(2a'+b')}{1-a'-b'}
\]
of valuation $1/3$, since $v(a')=1/3$, $v(b')=2/3$. The other terms have valuation at least $-1$, so $v(\cL(T))\ge-4/3$. Passing to $U$ adds $t_0/12-1$ to the logarithmic bound to give an absolute first coefficient bound. The relative frame adds $1/2$. These are the two asserted values of $D$.

\paragraph{Poles.}
The equation for $1/y$ has a simple zero at $1/T=0$. One rational local root has $v(T)=-\ell$. The others have $v(T)=2+\ell/3$ and local degree at most three. By \eqref{eq:wild}, $v(\cL(T))\ge-1,-2$ respectively. Hence the two groups of roots admit
\[
 \begin{array}{ll}
  12\ \text{roots}: & D=(3/2-\ell/12)_+\le1/2+(12-\ell)_+/12,\\
  36\ \text{roots}: & D=(5/2-(2+\ell/3)/12)_+\le4/3+(36-\ell)_+/36 .
 \end{array}
\]
Apply Lemma~\ref{lem:joint} to obtain the last row. In particular, the ordinary all-unit estimate already covers the entire loss at a pole of order at least $36$.

\section{Why two intervals improve the exponent}\label{sec:optimal}
For a cube-full $A$ the smallest positive $v_p(A)$ at a good prime is three. After scaling to unit contact this gives the bound $d=2/3$. The following elementary optimization explains both choices of $J$. It fixes the cover, the charges and the isolated estimates at good primes. It places no restriction on the frequency range other than compact support.

\begin{prop}\label{prop:opt}
Let $o$ be a nonzero step profile of compact support in $(0,\infty)$ with values in $\{0,1,2\}$ and $I_0=0$. Write $R=\int o\dR$ and $\lambda=R^{-1}\int_{o=2}dR$. For $w\ge0$ set
\[
       S_o(w)=\frac{12}{R}\left(\int I_{o(z)}(wz;1,2/3)\dR(z)-w\log2\right).
\]
Then $S_o(w)\le1+\rho_{\rm A}\lambda$. If the order-two set is a single interval, $S_o(w)\le1+\rho_{\rm B}\lambda$. Equality is attained by the respective profiles in Section~\ref{sec:input} at $w=1/6$.
\end{prop}

\begin{proof}
The case $w=0$ is immediate. For $w>0$ substitute $t=6wz$, set $j(t)=o(t/(6w))$ and put $F_i(t)=12I_i(t/6;1,2/3)-i$. Then
\[
 \frac{R}{6w}\big(S_o(w)-1-\rho\lambda\big)
      =\int_0^\infty \big(F_{j(t)}(t)-\rho\mathbf1_{j(t)=2}\big)\frac{dt}{t^2}
                 -2\log 2.
\]
For $\rho>0$ the integrand before division by $t^2$ is maximized by order zero outside $[1,11]$. On this interval $F_1=\min(t-1,11-t)\ge0$, and
\[
    \int_1^{11}F_1(t)\frac{dt}{t^2}-2\log2=\log(9/11).
\]
The increment $B(t)=F_2(t)-F_1(t)$ is piecewise linear through
\[
            (1,0),\quad(4,3),\quad(6,1),\quad(8,3),\quad(11,0).
\]
For $1<\rho<3$ choose order two precisely where $B(t)>\rho$. These two intervals have endpoints $1+\rho,7-\rho,5+\rho,11-\rho$. For a triangle with base $[a,b]$, slopes $1,-1$ and midpoint $v$, its integral against $dt/t^2$ is $\log(v^2/(ab))$. Thus the maximum is
\[
       \log\frac{9\cdot4^2\cdot8^2}
                      {11(1+\rho)(7-\rho)(5+\rho)(11-\rho)} .
\]
It vanishes at $\rho=\rho_{\rm A}$, the unique root in $(1,3)$ of
$11(16-(3-\rho)^2)(64-(3-\rho)^2)=9216$.

With a single interval, one can take one positive component of $B-\rho$, their full span, or neither. Indeed trimming a negative end and extending a positive end cannot decrease the integral. For the full span the negative triangle around six subtracts $\log(6^2/((7-\rho)(5+\rho)))$. The resulting expression is
\[
                       \log\frac{256}{11(1+\rho)(11-\rho)} .
\]
It vanishes at $\rho_{\rm B}$. At this value the single-component factors $16/((1+\rho)(7-\rho))$ and $64/((5+\rho)(11-\rho))$ are each less than $11/9$, so neither component alone gives equality.
\end{proof}

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(372,155)
\put(17,49){\color{muted}\line(1,0){337}}
\put(25,45){\color{muted}\line(0,1){100}}
\put(5,132){\makebox(0,0){\small $B(t)$}}
\put(361,49){\makebox(0,0){\small $t$}}
\put(15,81){\makebox(0,0){\scriptsize $1$}}
\put(15,145){\makebox(0,0){\scriptsize $3$}}
\linethickness{0.3pt}
\multiput(25,145)(5,0){46}{\color{muted}\line(1,0){1.3}}
\multiput(25,95.44)(5,0){63}{\color{link}\line(1,0){2.8}}
\put(356,96){\color{link}\makebox(0,0){\small $\rho_{\rm A}$}}
\put(71.43,49){\color{link!48}\line(0,1){46.44}}
\put(170.57,49){\color{link!48}\line(0,1){46.44}}
\put(199.43,49){\color{link!48}\line(0,1){46.44}}
\put(298.57,49){\color{link!48}\line(0,1){46.44}}
\linethickness{1.15pt}
\put(25,49){\color{ink}\line(1,1){96}}
\put(121,145){\color{ink}\line(1,-1){64}}
\put(185,81){\color{ink}\line(1,1){64}}
\put(249,145){\color{ink}\line(1,-1){96}}
\put(25,39){\makebox(0,0){\scriptsize $1$}}
\put(121,39){\makebox(0,0){\scriptsize $4$}}
\put(185,39){\makebox(0,0){\scriptsize $6$}}
\put(249,39){\makebox(0,0){\scriptsize $8$}}
\put(345,39){\makebox(0,0){\scriptsize $11$}}
\put(25,23){\makebox(0,0)[l]{\scriptsize Profile A}}
\put(25,8){\makebox(0,0)[l]{\scriptsize Profile B}}
\linethickness{3pt}
\put(71.43,23){\color{link}\line(1,0){99.14}}
\put(199.43,23){\color{link}\line(1,0){99.14}}
\put(70.84,8){\color{ink}\line(1,0){228.32}}
\end{picture}

\small\textit{Figure 1.} The gain from a second layer. The bars show the order-two sets.
\end{center}

For each profile $s-1=\rho\lambda$ exactly. A prime dividing the gap to order one costs $46\lambda$, so the resulting exponent is $46/\rho$. Allowing different weights at the twelve targets does not improve this isolated estimate, since their normalized optimization problems are identical. The optimization fixes the cover and local estimates. It concerns only the exponent.

\section{Summation}\label{sec:end}
Subtract $\lambda W_p$ from the bounds of Sections~\ref{sec:two} and~\ref{sec:three}. For $2\le\ell\le5$ at $2$ the residual is largest at $\ell=2$ since $2\lambda<1$. Appendix~\ref{sec:num} gives the remaining arithmetic. We can take
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Profile & lower bound on $s$ & upper bound on $\Phi$ & $b_2$ & $b_3$ & $E_b+s/Y$ below\\
\midrule
A & $1.3398756$ & $0.15498$ & $-0.246$ & $7.808$ & $0.698$\\
B & $1.3612585$ & $0.14555$ & $-0.194$ & $8.301$ & $0.815$\\
\bottomrule
\end{tabular}
\end{center}
The negative entries at $2$ bound a deficit after the joint gain has been included.

\begin{proof}[Proof of Proposition~\ref{prop:primitive}]
Multiply \eqref{eq:local} by $n_v\log p$ and sum. Since $\sum_{v\mid p}n_v=1$, the desired gains sum to $s\log A$. The content term cancels the one in \eqref{eq:global}. Using $\log A\ge H-1/Y$ gives
\begin{align*}
        (s-1)H&\le C_*+\lambda\sum_p W_p\log p,\\
        C_*&=(6+b_2)\log 2+b_3\log 3+48\Phi+E_b+s/Y .
\end{align*}
Using the two rows above,
\[
 \frac{C_*}{(s-1)\log2}<
 \begin{cases}
     87.89 &\text{in profile A},\\
     83.65 &\text{in profile B}.
 \end{cases}
\]
Proposition~\ref{prop:opt} gives $46\lambda/(s-1)=46/\rho$ in each case. This proves \eqref{eq:primitive}. The starting thresholds $2^{88}|C|$ and $2^{84}|C|$ are part of the argument.
\end{proof}

\appendix
\section{Reproducing the numerical bounds}\label{sec:num}
This appendix gives formulas for checking the numerical comparisons using rational arithmetic, including the small allowance for the algebraic endpoints.

\paragraph{Archimedean terms.}
Write $F_0(x)=x\log x$, $F_0(0)=0$ and $\Gamma_0=\gamma+\log(2\pi)$. For each frequency interval $[u,v)$ of constant order $j$, form $(l,h,j)=(1/v,1/u,j)$ and collect the triples in $\cI$. The same-mark and positive reflection terms are
\begin{align*}
 \mathcal C(o)={}&\tfrac12\sum_{\cI}j^2
  \bigl[F_0(h)-F_0(l)-F_0(h-l)-(h-l)\Gamma_0\bigr]\\
 &-\tfrac12\sum_{h\le l'} jj'
  \bigl[F_0(h'-l)-F_0(l'-l)-F_0(h'-h)+F_0(l'-h)\bigr],\\
 \mathcal D_+(o)={}&\tfrac14\sum_{\cI^2} jj'
  \bigl[F_0(h+h')-F_0(h+l')-F_0(l+h')+F_0(l+l')\bigr].
\end{align*}
The second sum in $\mathcal C$ uses each distinct pair once. The reflection sum and the following contact sum use all ordered pairs, including the diagonal:
\[
  \mathcal S(o)=\tfrac12\sum_{\cI^2}jj'\sum_{(p,q)\in\mathcal P}
       \log p\,[\min(h,h'/q)-\max(l,l'/q)]_+ .
\]
The factor $1/2$ here comes from the ramification index. The separate factor $1/2$ in \eqref{eq:phi} comes from the scalar subtraction.

\paragraph{Weighted terms.}
For \eqref{eq:s} take $w=1/6$. On $[u,v)$ let $a=1$ for $j=1$ and $a=d$ for $j=2$. Clip $a/w$ and $(2-a)/w$ to $[u,v]$ to obtain $x$ and $y$. The integral on this interval is
\[
       \frac j2\left(w\log\frac{xy}{uv}
            +a(1/x-1/y)+2(1/y-1/v)\right).
\]
The following intermediate values are rounded to seven decimal places.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & A & B\\
\midrule
$R$ & $1.1871535$ & $1.2156755$\\
$\lambda$ & $0.2342263$ & $0.2521928$\\
$s_{1/2}$ & $1.0961027$ & $1.0817448$\\
$s_{3/4}$ & $1.4083486$ & $1.4488551$\\
$J_2$ & $1.2635266$ & $1.2338819$\\
$J_3$ & $0.7738789$ & $0.8225879$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Unweighted terms.}
For each $p=2,3$, subdivide $[1,p)$ at all frequency endpoints divided by powers of $p$ that put them in this band. For each resulting $[u,v)$ evaluate the order list at its midpoint. Multiply the smaller endpoint saving from \eqref{eq:Q} by $(1/u-1/v)/R$ and sum, using the all-ones formula when necessary. For example, take $p=2$, $c=3/8$, $D=1$ in profile A. On $1\le u<(11-\rho_{\rm A})/8$ the list is $(1,1,2,2)$. Read the last two slots first. Formula~\eqref{eq:Q} gives $Q(0)=45/64$ and $Q(1)=9/16$. The isolated sum $-3/8$ thus rises to at least $3/16$ in base units.

The following are strict upper bounds after subtracting $\lambda W_p$. The rows agree with the two local tables, with $2\le\ell\le5$ evaluated at $\ell=2$.
\begin{center}\small
\begin{tabular}{@{}lrr@{\qquad}lrr@{}}
\toprule
At $2$ & A & B & At $3$ & A & B\\
\midrule
$n\ge2$ & $-0.246$ & $-0.194$ & all units & $7.630$ & $8.193$\\
$m=3$ & $-1.848$ & $-2.163$ & $n\ge2$ & $7.496$ & $8.061$\\
$4\le m\le5$ & $-1.570$ & $-1.270$ & $m\ge3$ & $7.808$ & $8.301$\\
$m=6$ & $-1.399$ & $-1.094$ & $m=1$ & $7.096$ & $7.537$\\
$m\ge7$ & $-0.766$ & $-0.484$ & $m=2$ & $7.252$ & $7.747$\\
$m=1$ & $-0.780$ & $-0.850$ & $n=1$ & $7.496$ & $8.061$\\
$m=2$ & $-1.314$ & $-1.507$ & $\ell\ge1$ & $7.630$ & $8.193$\\
$n=1$ & $-0.246$ & $-0.194$ & & &\\
$\ell=1$ & $-0.778$ & $-0.690$ & & &\\
$2\le\ell\le5$ & $-0.379$ & $-0.308$ & & &\\
$\ell\ge6$ & $-2.491$ & $-2.282$ & & &\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Rounding.}
Reduce logarithm arguments to $1\le x\le2$ by powers of two. Put $t=(x-1)/(x+1)$. Bound $\log x$ below by $2\sum_{j=0}^{20} t^{2j+1}/(2j+1)$ and add $2t^{43}/(43(1-t^2))$ for an upper bound. Use $\Gamma_0>2.415$, which follows from $\gamma>H_{10000}-\log10001$ and $\pi>3.14159$, with $H_k$ the harmonic sum. The positive fractional powers in $E_b$ can be rounded up by integer powering on a grid of mesh $10^{-22}$. 

\paragraph{Algebraic endpoints.}
For a rational check use
\[
  a_{\rm A}=1.4510563878664701,\qquad
  a_{\rm B}=1.4324696599366211,\qquad \eta=10^{-16}.
\]
Substitution in the two polynomial equations of Section~\ref{sec:optimal} gives $a_i<\rho_i<a_i+\eta$. The following error estimates justify working at the lower endpoints. They apply also to the expression bounding $\Phi$ from above with $\Gamma_0$ replaced by $2.415$.

The order changes on a set of total length at most $4\eta$. Since $R\ge10/11$, the changes of $R,\lambda,s_d,J_p$ are at most $4\eta,5\eta,150\eta,20\eta$ respectively, using \eqref{eq:s} and \eqref{eq:J} with $d=1/2,2/3,3/4$. For the loss \eqref{eq:loss}, the affected base frequencies have $dR$-measure at most $60\eta$. Indeed, summing the possible dilation factors gives $1+2+4+8$ or $1+3+9$. The saving lies in $[0,8]$ by \eqref{eq:Q}, since $D\le2$, $r=1/2$ and $\sum p^{-i}\le2$. Thus each $L_p$ changes by less than $600\eta$.

In the kernel formulas above every endpoint changes by at most $\eta$ in reciprocal frequency. Each argument of $F_0$ is identically zero or belongs to $[10^{-3},2]$, where $|F_0'|<10$. With at most five intervals, orders at most two and five prime powers, summing the resulting errors in \eqref{eq:phi} gives less than $10^4\eta$ for $R\Phi$. For instance the unordered cross terms contribute at most $10\cdot2\cdot4\cdot20\eta$ before halving. The ordered reflection terms contribute at most $25\cdot4\cdot20\eta$ before halving. Each overlap length changes by at most $2\eta$. Using $R\ge10/11$ and the computed upper expression of absolute value less than one at the grid point gives an error below $2\cdot10^4\eta$ for that expression.

Consequently $10^5\eta$ suffices for every entry in the deficit tables and every input to the summation bound. The script allows $10^{-10}$ and checks the final quotients using the outward bounds displayed in Section~\ref{sec:end}. The exponents themselves are enclosed directly by $46/(a_i+\eta)$ and $46/a_i$.

\paragraph{Supplementary checks.}
The file \texttt{check\_bounds.py} uses exact fractions for the numerical checks. In \texttt{Kernel.lean}, the one- and two-evaluation propagation bounds follow from explicit assumptions on an abstract local frame. The file also checks the shifted transfer and the real inequalities for the two positive-weight pivots. In \texttt{Savings.lean}, the concavity argument reducing \eqref{eq:Q} to its endpoints is checked for arbitrary finite lists. These Lean checks do not construct the frame or prove the full local comparison.

\paragraph{Provenance and scope.}
This work grew out of a focused investigation of gaps between full integers following recent advances in spectral height inequalities. At the contributor's direction, OpenAI Codex developed the argument, searched for related work, explored frequency profiles numerically, prepared the rational-arithmetic and Lean checks and drafted the manuscript. The spectral input is a recent preprint. The finite classifications are cited as reported and were not rerun. This manuscript has not been formally verified or independently refereed.

\end{document}